\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\revA}{db47d7efe7c2cb28991c0bc3a2b3f8be6485c96a3a785a9519dad4ed1c646a8e}
\newcommand{\revB}{dbdb07dba49e0b591e8f22c786ffe19a1b93a0b6046524b6e9a4037879aceba7}

\newcommand{\N}{\mathbb N}
\newcommand{\card}[1]{\##1}
\newcommand{\rg}[1]{[#1]}
\newcommand{\Cmp}{C_{\sigma,A}}

\title{Counting compression shapes, the exact dimension threshold and compression volumes for subspaces of arrays}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Compression shapes, thresholds and volumes for subspaces of arrays}

\hypersetup{
  pdftitle={Counting compression shapes, the exact dimension threshold and compression volumes for subspaces of arrays},
  pdfauthor={Yifeng Li},
  pdfsubject={Let U be a subspace of arrays over a field K indexed by finite sets M\_0, ..., M\_d. A shape p is attainable for U if a selection of p\_0 slices in the first direction and matrices over the image of a ring homomorphism f from R to K in the others map U onto all arrays of shape p. We prove that attainable shapes form a down-set, that dim U is at most the number of attainable shapes with 1 <= p\_i <= \#M\_i when f(R) is infinite, the exact dimension threshold of attainability, and volume bounds with dyadic loss 2(t+1)\textasciicircum d, of optimal order for fixed d. All statements are proved in Lean 4.},
  pdfkeywords={tensors, subspaces of arrays, compression, shifting, restriction, hyperbolic cross, formal verification}
}

\setlist[enumerate]{label=(\alph*),align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $U$ be a subspace of arrays over a field $K$ indexed by finite sets $M_0,\dots,M_d$. A shape $p$ is attainable for $U$ if a selection of $p_0$ slices in the first direction and matrices over the image of a ring homomorphism $f\colon R\to K$ in the others map $U$ onto all arrays of shape $p$. We prove that attainable shapes form a down-set, that $\dim U$ is at most the number of attainable shapes with $1\le p_i\le\card{M_i}$ when $f(R)$ is infinite, the exact dimension threshold of attainability, and volume bounds with dyadic loss $2(t+1)^d$, of optimal order for fixed $d$. All statements are proved in Lean~4.
\end{abstract}


This note registers the theorems of batches \texttt{B0090} and \texttt{B0168} of
\cite{clarelab2026math}. They concern maps that send a subspace of arrays onto all arrays of a
smaller box shape. The three theorems of \texttt{B0168} contain the three theorems of
\texttt{B0090}, which treat three-way arrays over one set, and only the former are printed. Each
theorem below states exactly what its Lean statement states.

\section{Statements}\label{sec:statements}

For $n\in\N$ we write $\rg n=\{j\in\N : j<n\}$, and $\N^k$ carries the coordinatewise order. As in
the Lean statements, the fields, rings and finite sets below lie in the universe \texttt{Type} of Lean.

\emph{Tensor maps.} Let $K$ be a field, $N_0,\dots,N_{k-1}$ finite sets and $p\in\N^k$. Matrices
$A_i\in K^{\rg{p_i}\times N_i}$ for $i<k$ define the linear map
$T_A\colon K^{N_0\times\dots\times N_{k-1}}\to K^{\rg{p_0}\times\dots\times\rg{p_{k-1}}}$,
\[
  (T_Ax)(j)=\sum_{u\in N_0\times\dots\times N_{k-1}}\ \prod_{i<k}A_i(j_i,u_i)\,x(u).
\]

\emph{Attainable shapes.} Let $K$ be a field, $R$ a commutative ring, $f\colon R\to K$ a unital ring
homomorphism, $d\in\N$, $M_0,\dots,M_d$ finite sets with $q_i=\card{M_i}$, and
$U\le K^{M_0\times\dots\times M_d}$ a subspace. For $p\in\N^{d+1}$, a map
$\sigma\colon\rg{p_0}\to M_0$ and matrices $A_i\in R^{\rg{p_i}\times M_i}$ for $1\le i\le d$, let
$\Cmp\colon K^{M_0\times\dots\times M_d}\to K^{\rg{p_0}\times\dots\times\rg{p_d}}$ be the linear map
\[
  (\Cmp x)(j_0,\dots,j_d)=\sum_{u_1\in M_1,\dots,u_d\in M_d}\ \prod_{i=1}^{d}f\bigl(A_i(j_i,u_i)\bigr)\,
  x\bigl(\sigma(j_0),u_1,\dots,u_d\bigr).
\]
The shape $p$ is \emph{attainable} for $U$ if there are an injective $\sigma$ and matrices $A_i$ as
above with $\Cmp(U)=K^{\rg{p_0}\times\dots\times\rg{p_d}}$.

\begin{theorem}[Counting compression shapes]\label{thm:count}
\leavevmode
\begin{enumerate}
\item Let $K$, $R$, $f$, $d$, $M_0,\dots,M_d$ and $U$ be as above. If $p'\le p$ in $\N^{d+1}$ and
  $p$ is attainable for $U$, then $p'$ is attainable for $U$.
\item In the situation of (a), if $f(R)$ is infinite, then
  \[
    \dim U\le\card\{p\in\N^{d+1} : 1\le p_i\le q_i\text{ for all }i,\ p\text{ is attainable for }U\}.
  \]
\item Let $K$ be a field, $k\in\N$, $q\in\N^k$ and $D\subseteq\rg{q_0}\times\dots\times\rg{q_{k-1}}$
  a down-set, that is, $v\in D$ whenever $v\le u$ and $u\in D$. Let
  $U_D=\{x\in K^{\rg{q_0}\times\dots\times\rg{q_{k-1}}} : x(u)=0\text{ for all }u\notin D\}$. Then
  $\dim U_D=\card D$. For every $p\in\N^k$ with $p_i\ge1$ for all $i$ such that every $u\in D$
  has an index $i$ with $u_i+1<p_i$, no matrices $A_i\in K^{\rg{p_i}\times\rg{q_i}}$ satisfy
  $T_A(U_D)=K^{\rg{p_0}\times\dots\times\rg{p_{k-1}}}$. For every $u\in D$, let
  $E_i\in K^{\rg{u_i+1}\times\rg{q_i}}$ consist of the first $u_i+1$ rows of the $q_i\times q_i$
  identity matrix; then $T_E(U_D)=K^{\rg{u_0+1}\times\dots\times\rg{u_{k-1}+1}}$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Exact dimension threshold for compression onto boxes with positive sides]\label{thm:threshold}
\leavevmode
\begin{enumerate}
\item Let $K$, $R$, $f$, $d$, $M_0,\dots,M_d$ and $U$ be as above with $f(R)$ infinite, and let
  $p\in\N^{d+1}$. If
  \[
    \prod_{i=0}^{d}q_i<\dim U+\prod_{i=0}^{d}\max(q_i+1-p_i,0),
  \]
  then $p$ is attainable for $U$.
\item Let $K$ be a field, $k\in\N$ and $q,p\in\N^k$ with $p_i\ge1$ for all $i$. The subspace $U$
  of arrays $x\in K^{\rg{q_0}\times\dots\times\rg{q_{k-1}}}$ with $x(u)=0$ whenever
  $u_i\ge p_i-1$ for every $i$ has
  \[
    \dim U=\prod_{i<k}q_i-\prod_{i<k}\max(q_i+1-p_i,0),
  \]
  and no matrices $A_i\in K^{\rg{p_i}\times\rg{q_i}}$ satisfy
  $T_A(U)=K^{\rg{p_0}\times\dots\times\rg{p_{k-1}}}$.
\end{enumerate}
\end{theorem}

\Cref{thm:threshold} replaces the theorems \texttt{R0207} and \texttt{R0208} of batch
\texttt{B0090}: \texttt{R0207} makes a subspace $U$ of arrays over $M\times M\times M$, for a
nonempty finite set $M$ with $q$ elements and a field of characteristic zero, attainable for
$(p_0,p_1,p_2)$ with $p_1,p_2\ge1$ and integer matrices once $(p_0+p_1+p_2-1)q^2\le\dim U+q$, and
\texttt{R0208} is (b) for $k=3$, equal sides $q$ and $p_i\le q+1$.

For $n\in\N$ let $H_n=\sum_{m=1}^{n}1/m$ be the $n$th harmonic number.

\begin{theorem}[Compression volumes and the optimal order of the dyadic loss for fixed $d$]\label{thm:volume}
\leavevmode
\begin{enumerate}
\item Let $K$, $R$, $f$, $d$, $M_0,\dots,M_d$ and $U$ be as above with $f(R)$ infinite and
  $\dim U>0$. There is a shape $p\in\N^{d+1}$ with $p_i\ge1$ for all $i$ that is attainable for $U$
  and satisfies
  \[
    \dim U\le\card\Bigl\{u\in\N^{d+1} : 1\le u_i\le q_i\text{ for all }i,\ \prod_{i=0}^{d}u_i\le
    \prod_{i=0}^{d}p_i\Bigr\}
    \quad\text{and}\quad
    \dim U\le\prod_{i=1}^{d}H_{q_i}\cdot\prod_{i=0}^{d}p_i .
  \]
  For every $t\in\N$ with $q_i\le2^t$ for all $i$ there is $a\in\N^{d+1}$ with $a_i\le t$ for all
  $i$ such that $(2^{a_0},\dots,2^{a_d})$ is attainable for $U$ and
  $\dim U\le2(t+1)^d\,2^{a_0+\dots+a_d}$.
\item Let $K$ be a field and $t,d\in\N$. The subspace $U$ of arrays
  $x\in K^{\rg{2^t}^{d+1}}$ with $x(u)=0$ whenever $\prod_{i=0}^{d}(u_i+1)>2^t$ satisfies
  \[
    \binom td\,2^t\le2^d\dim U,
  \]
  and for every $p\in\N^{d+1}$ and all matrices $A_i\in K^{\rg{p_i}\times\rg{2^t}}$ with
  $T_A(U)=K^{\rg{p_0}\times\dots\times\rg{p_d}}$ one has $\prod_{i=0}^{d}p_i\le2^t$.
\end{enumerate}
\end{theorem}

\Cref{thm:volume} replaces the theorem \texttt{R0209} of batch \texttt{B0090}, which makes every
nonzero subspace $U$ of arrays over $M\times M\times M$, for a finite set $M$ with at most $2^t$
elements and a field of characteristic zero, attainable for a shape $(2^{a_0},2^{a_1},2^{a_2})$
with $a_i\le t$ and integer matrices such that $\dim U\le8(t+1)^3\,2^{a_0+a_1+a_2}$.

\section{Earlier work}\label{sec:earlier}

\emph{\Cref{thm:count}.} For an $n\times k$ array of vectors in $F^m$ over an infinite field $F$,
\cite[Theorem~6.1, p.~40]{ALPEdge} gives integers $\lambda_1\ge\dots\ge\lambda_k\ge0$ such that,
after a generic change of basis of rows and columns and a lower unitriangular correction, the
entries in the positions $(i,l)$ with $i\le\lambda_l$ form a basis of the span of the transformed
array; and \cite[Section~1, p.~2]{CDGGin} records that multigraded generic initial ideals are Borel
fixed. New are the count of (b), with the selection of slices in the first direction and factors
from the image of an arbitrary ring homomorphism with infinite image, the down-set property (a),
and the coordinate subspaces of down-sets in (c).

\emph{\Cref{thm:threshold}.} \cite[Theorem~11.12, p.~108]{WZSpectra} states that a subspace $V$ of
dimension $e$ of $F^{n_1}\otimes\dots\otimes F^{n_\ell}$, with integers $0\le b_i\le n_i$ such that
$e\le(b_1+1)\cdots(b_\ell+1)-1$ and $\max_in_i+e<\card F$, meets $W_1\otimes\dots\otimes W_\ell$
only in $0$ for some subspaces $W_i\le F^{n_i}$ of dimension $n_i-b_i$, and p.~109 of the same
work shows, over every field, that the hypothesis on $e$ cannot be relaxed. Read through the
annihilator of $U$ with $b_i=q_i-p_i$, this is the threshold of \cref{thm:threshold}(a) for
$1\le p_i\le q_i$ with arbitrary factors over sufficiently large fields. New are the exact
threshold with the selection of slices and factors from $f(R)$ for every number of directions, all
side lengths and every $p\in\N^{d+1}$, and the subspaces of (b) for every shape with positive
sides.

\section{Lean}\label{sec:lean}

{\raggedright The formal proofs are in the directories \path{batches/B0090} and
\path{batches/B0168} of \cite{clarelab2026math}, last changed at the commits
\href{https://github.com/clareLab/math/tree/\revA/batches/B0090}{\texttt{\revA}} and
\href{https://github.com/clareLab/math/tree/\revB/batches/B0168}{\texttt{\revB}}.
The file \path{batches/B0168/B0168/Statements/Main.lean} defines the maps $\Cmp$ and $T_A$ as
\texttt{B0168.compressN} and \texttt{B0168.tensorMapN}, attainability as
\texttt{B0168.IsCompressible}, and the statements of
\cref{thm:count,thm:threshold,thm:volume} as the propositions
\texttt{B0168.Statements.CompressionShapeCount},
\texttt{B0168.Statements.CompressionThreshold} and
\texttt{B0168.Statements.CompressionVolume}. The file \path{batches/B0168/B0168/Verify.lean}
proves them as the theorems \texttt{B0168.R0421}, \texttt{B0168.R0422} and \texttt{B0168.R0423}
and prints their axioms. The file \path{batches/B0090/B0090/Statements/Main.lean} states the
theorems of batch \texttt{B0090} as the propositions
\texttt{B0090.Statements.ArrayCompression},
\texttt{B0090.Statements.ArrayCompressionLowerBound} and
\texttt{B0090.Statements.DyadicBoxCompression}, and
\path{batches/B0090/B0090/Verify.lean} proves them as the theorems \texttt{B0090.R0207},
\texttt{B0090.R0208} and \texttt{B0090.R0209} and prints their axioms. The file
\path{batches/B0168/B0168/ThreeWay.lean} proves the propositions of \texttt{R0207} and
\texttt{R0209} once more, as \texttt{B0168.arrayCompression} and
\texttt{B0168.dyadicBoxCompression\_threeWay}, from the lemmas behind
\cref{thm:threshold,thm:volume}. The directory \path{batches/B0168/B0090} holds
unchanged copies of the files of batch \texttt{B0090} on which the proofs depend. Both batches are
built with Lean~4 version~4.36.0 and Mathlib at commit
\texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.
For each of the six theorems the build prints the line ``depends on axioms: [propext,
Classical.choice, Quot.sound]''.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\end{document}